\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1.09in,vmargin=1.01in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{14465D}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 16, 2026}
\hypersetup{pdftitle={Exact CSS decoding and Ising marginal maximization at bounded pathwidth},pdfauthor={Yan Ru Pei}}
\title{\bfseries Exact CSS decoding and Ising marginal\\ maximization at bounded pathwidth}
\begin{document}
\maketitle
\begin{abstract}
On a graph of bounded pathwidth one can often score a proposed answer
by a small transfer matrix. Finding the highest score can still be
NP-hard. We prove this for logical bit-flip decoding of CSS codes at
every fixed rational error rate strictly between zero and one half.
The matrices are fixed at each length and the instance is encoded in
the syndrome. We also prove hardness for visible-spin marginals in
zero-field Ising models on simple bipartite graphs of pathwidth at
most 34. Only the coupling signs vary at a given length. With a larger
constant width bound, the visible vertices can be exactly the leaves.
Both constructions have bounded degree. They encode a path count in
the difference of two positive transfer weights. For comparison we
derive a fully polynomial approximation scheme for class success
probability at fixed CSS incidence treewidth.
\end{abstract}

A decoder can return the most probable individual error and still
miss the most probable logical class. Many distinct errors have the
same effect on the encoded information. The decoder must add their
probabilities before comparing the classes. The same order of operations
appears when some spins in a magnet are visible and the rest are summed
out. A maximizing configuration of the whole magnet need not give the
most probable visible configuration.

The distinction between summing and maximizing is familiar in hidden
Markov models \cite{bbv} and Bayesian networks \cite{dc}. In quantum
decoding, hardness results include those of Iyer and Poulin \cite{ip}
and Fischer and Miyake \cite{fm}. A separate question is how efficiently
one can evaluate a prescribed target, as in Cheng and Pan
\cite[Theorem 1.1]{cp}. The logical parity approach in \cite{pei} uses
information about the mass of the heaviest class. Here we give the checks
explicitly and allow any supported syndrome, meaning one with positive
probability.

Our construction starts with a bounded-width path problem. A positive
matrix has a constant component carrying the same weight for every proposed
word. A second component counts the valid paths. This use of a common
background has a precedent in the stochastic realization of word functions
\cite{tur}. We need both components to arise from a single physical error
rate, or from Ising interactions of a single magnitude. The two realizations
use the same local Boolean table. The constants in the constructions are
large, and the CSS code has distance one.

\section{The decoding problem}

All vector spaces of bits are over \(\mathbb F_2\). A CSS code is specified by
binary check matrices \(H_X,H_Z\) on \(N\) qubits with \(H_ZH_X^{\mathsf T}=0\).
An error \(e\) applies \(X\) on its support. Its syndrome is \(s=H_Ze\).
Two errors in the fibre of \(s\) have the same logical effect if their
difference belongs to \(C_X=\operatorname{row}(H_X)\).
For independent errors of common probability \(p\), the score of a class is
\begin{equation}\label{eq:score}
  W(e+C_X)=\sum_{u\in e+C_X} p^{|u|}(1-p)^{N-|u|}.
\end{equation}
Conditioning divides every score by the same syndrome probability. The task is
to return any maximizer, represented by an error in that class. The graph has
a vertex for each row of either matrix and each qubit, with an edge for each
nonzero entry. A path decomposition is a sequence of bags covering all vertices
and edges in which each vertex occurs in an interval. Its width is the largest
bag size minus one.

\begin{theorem}\label{thm:main}
There is a uniform family of CSS codes indexed by \(L\ge1\), independent of
\(p\), with \(N=\Theta(L)\) qubits and \(L\) logical qubits. Both check
weights, the number of checks incident to any qubit and the pathwidth of
the combined graph are bounded by absolute constants. The matrices and
a path decomposition can be constructed in time polynomial in \(L\).

For every fixed rational \(0<p<1/2\), deciding whether some class at a
given syndrome has score at least a given rational threshold is NP-complete
on this family. Finding a maximizer is NP-hard. At a given length only the
syndrome encodes the graph instance for the search problem. Every syndrome
is supported. Any specified class can be scored exactly in polynomial time.
\end{theorem}

\section{A count inside a positive sum}

We use the Best-Layer-Coloring theorem of Brejov\'a, Brown and Vina\v r
\cite[Section 4.1, Theorem 3]{bbv}. In a directed graph with \(L\) layers
of at most 30 vertices each, edges run from one layer to the next. Each
vertex is black or white. For a word \(x\in\{0,1\}^L\), let \(C(x)\) count
the paths from the first layer to the last that visit the prescribed colour
\(x_i\) at each layer \(i\). Deciding whether \(\max_x C(x)\ge T\) is
NP-complete.

Index the vertices of each layer by distinct elements of a set of size
\(D=32\), written as five bits. For a choice \(y_i\) of index in every
layer, let \(P_i\) require that \(y_i\) is present and has colour \(x_i\).
For \(i>1\), also require the edge \(y_{i-1}\to y_i\). Thus
\[
 C(x)=\sum_{y_1,\ldots,y_L}\prod_{i=1}^L P_i,
\]
where the predicates take values zero and one. The problem with using these
factors directly is that every physical error has positive probability.

Insert bits \(r_1,\ldots,r_{L-1}\), fix \(r_0=r_L=0\), and introduce a
private bit \(d_i\) at each layer. Define a Boolean function of the local bits by
\begin{equation}\label{eq:test}
 F_i=
 \begin{cases}
  {\bf1}\{r_{i-1}=r_i\} &\text{if }P_i=1,\\
  {\bf1}\{d_i=0\} &\text{if }P_i=0.
 \end{cases}
\end{equation}
Write \(h=(y,r,d)\) for all the free hidden bits. For any \(w>1\) we claim
\begin{equation}\label{eq:lift}
 \sum_h w^{\sum_i F_i}
   =\tfrac12\left[D^L\{2(w+1)\}^L+\{2(w-1)\}^L C(x)\right].
\end{equation}

Indeed, fix \(x,y\). Sum over \(d_i\) to obtain a matrix with row
\(r_{i-1}\) and column \(r_i\). The two possibilities are
\[
 M_1=2\begin{pmatrix}w&1\\1&w\end{pmatrix},\qquad
 M_0=(w+1)\begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
Both act on the constant vector by \(2(w+1)\).
On the difference vector \((1,-1)^{\mathsf T}\), the first acts by
\(2(w-1)\) and the second by zero. Summing the internal \(r_i\)'s takes
the \(00\) entry of the product, half the sum of its two eigenvalues.
Every index sequence contributes the same constant term. Only a valid
path contributes the second term. This proves \eqref{eq:lift}, including
the case of one layer.

\section{Making the table part of the syndrome}

We now implement \eqref{eq:test} without changing the checks as the graph
changes. Write \(u_i\) for the list of free bits in
\((x_i,y_{i-1},y_i,r_{i-1},r_i,d_i)\), omitting \(y_0\) and the fixed
boundary bits. Each list has \(k_i\le14\) bits. Set \(K=2^{14}\).
Every bit occurs in one or two consecutive lists.

For a nonzero mask \(a\in\mathbb F_2^{k_i}\), allocate \(2K\) qubits to
the parity \(a\cdot u_i\). A linear map \(G\) takes the vector \(v=(x,h)\)
to all these parities with their repetitions. It is injective because it
includes every singleton. Designate one singleton copy per bit as its
representative, choosing the first occurrence. For every other qubit make
a Z check equating it to the sum of the representatives in its parity.
These equations have distinct pivots outside the representatives, so
\(\ker H_Z=\operatorname{im}G\) and \(H_Z\) has full row rank.
Take as X checks the vectors \(G(0,e_j)\), one for each hidden coordinate
unit vector \(e_j\). They are independent and commute with the Z checks.
The number of logical qubits is consequently \(\dim\ker H_Z-\dim C_X=L\).

For any offset \(b\), the fibre of \(s=H_Zb\) consists exactly of
\begin{equation}\label{eq:fibre}
 b+G(x,h).
\end{equation}
At fixed \(x\), varying \(h\) visits each member of one class once. Different
words give different classes. Given the offset used in the reduction, one
recovers \(x\) from any representative of the returned class by subtracting
\(b\) and reading the designated visible positions.

To select the offset, put
\[
 c_{i,a}=2^{14-k_i}\sum_{u\in\mathbb F_2^{k_i}}
                  F_i(u)(-1)^{a\cdot u},
 \qquad a\in\mathbb F_2^{k_i}.
\]
These integers satisfy \(|c_{i,a}|\le K\). Walsh inversion gives
\(\sum_a c_{i,a}(-1)^{a\cdot u}=K F_i(u)\).
In the block for \(a\ne0\), set \(K+c_{i,a}\) offsets to zero and the
remaining \(K-c_{i,a}\) to one. Its Hamming weight in \eqref{eq:fibre} is
\(K-c_{i,a}(-1)^{a\cdot u_i}\).
Summing over the nonzero masks yields
\begin{equation}\label{eq:cost}
 |b+G(x,h)|=B-K\sum_i F_i(u_i),\qquad
 B=\sum_i\big[(2^{k_i}-1)K+c_{i,0}\big].
\end{equation}
Thus the same linear map implements all local tables. Even the offset of
a representative qubit may be nonzero. Its value is accounted for in
\(H_Zb\).

\section{Width and complexity}

Let \(Q_i\) be the qubits allocated at layer \(i\), so
\(|Q_i|=2K(2^{k_i}-1)\). This proves the length bound and shows that all
local constructions have constant size, albeit with a large constant.
Each Z check has weight at most 15. A representative occurs only in checks
for its one or two lists. Each X check is confined to the lists containing
its hidden bit, and each qubit meets at most 14 X checks. For bag \(i\)
take \(Q_{i-1}\cup Q_i\cup Q_{i+1}\) with nonexistent sets empty, all
Z checks whose pivots lie in \(Q_i\), and all X checks whose hidden bits
first occur at \(i\). Every incident qubit of a check is in its bag and
the bags of a qubit are consecutive. This proves the width and construction
claims.

Put \(\rho=p/(1-p)\) and \(w=\rho^{-K}>1\). Equations
\eqref{eq:score}, \eqref{eq:lift} and \eqref{eq:cost} give the exact class score
\begin{equation}\label{eq:affine}
 W_x=\frac{(1-p)^N\rho^B}{2}
  \left[D^L\{2(w+1)\}^L+\{2(w-1)\}^L C(x)\right].
\end{equation}
The coefficient of \(C(x)\) is positive. Replacing \(C(x)\) by \(T\) in
\eqref{eq:affine} supplies the decision threshold. All exponents are
\(O(L)\) and for fixed rational \(p\) the threshold has polynomial bit
length, including the input length of \(T\). The construction is a
polynomial many-one reduction. With a search oracle one instead recovers
a maximizing \(x\) and counts its paths by the usual forward recurrence,
adding predecessor counts at each allowed vertex. This works for every
tie and uses just one call.

For membership in NP take a candidate error \(e\), check its syndrome
and sum the weights of \(e+G(0,h)\) over \(h\). This works also for
syndromes outside the reduction. At each layer the transfer needs only
the shared \(y_i,r_i\) bits after summing the private bits and previous
state. If \(p=a/b'\), use integer factors \(a\) and \(b'-a\) and divide
by \((b')^N\) at the end. Even intermediate sums have polynomial bit
length, since there are only \(2^{O(L)}\) terms, each bounded by
\((b')^N\). This proves Theorem~\ref{thm:main}.

\section{Limits of the reduction}

The hardness concerns exact maximization. Indeed, for the constructed
syndromes \(0\le C(x)\le D^L\), so
\[
 \frac{\max_x W_x}{\min_x W_x}
 \le 1+\left(\frac{w-1}{w+1}\right)^L.
\]
At fixed \(p\) every word is asymptotically near optimal in relative score.
Moreover a single visible singleton column of \(G\), meaning the image
of a visible unit vector, is a nontrivial logical X operator supported in
one layer. The family has bounded distance.

The syndrome restriction also matters. At zero syndrome the trivial class
is always a maximizer for independent bit flips of rates \(p_j\le1/2\).
Indeed, take a linear map \(A\) with kernel \(C_X\). The Fourier coefficient
\(\mathbb E(-1)^{t\cdot Ae}\) equals
\(\prod_{j:(A^{\mathsf T}t)_j=1}(1-2p_j)\ge0\).
Fourier inversion therefore maximizes the mass of \(Ae\) at zero, and
conditioning on zero syndrome retains that class. The argument applies to
every CSS code.

In fact a single Z operator on a designated visible representative
commutes with all X checks and anticommutes with the corresponding
visible logical X. This gives the distance-one assertion.

\section{An Ising realization with one coupling magnitude}

The count in \eqref{eq:lift} also occurs when one maximizes the marginal
weight of a subset of spins. Put a spin \(\sigma_i\in\{-1,1\}\) at each
vertex of a simple graph. Fix a rational \(q>1\). An edge \(ij\) of sign
\(\epsilon_{ij}\in\{-1,1\}\) has weight
\(q^{{\bf1}\{\sigma_i\sigma_j=\epsilon_{ij}\}}\).
Up to a constant per edge, these are zero-field Ising interactions
of magnitude \(\frac12\log q\). For an assignment \(z\) of the visible
spins, define \(M(z)\) by summing the product of edge weights over the
remaining spins.

\begin{theorem}\label{thm:ising}
For each such \(q\), deciding whether \(\max_z M(z)\) reaches a rational
threshold is NP-complete on a uniform family of simple bipartite graphs
of bounded degree and pathwidth at most 34. The unsigned graph and visible
set depend only on \(L\). Finding a maximizer is NP-hard even though the
partition function and each specified marginal weight can be computed
exactly in polynomial time.
\end{theorem}

\paragraph{Four terminals.}
Use the four-by-four interaction matrix of Chamon, Green and Yang
\cite[Eq.~(4)]{cgy}. Each of four new summed spins is adjacent to all
four distinct terminal spins. The diagonal edges are negative and the
others positive. If a row has \(j\) negative entries after multiplication
of each column by its terminal spin, summing its center gives
\(q^j+q^{4-j}\). When the terminal product \(P\) is positive, every row
has odd \(j\). Otherwise one row is constant and the other three are
balanced. The respective weights are
\[
 A=(q^3+q)^4,\qquad B'=(q^4+1)(2q^2)^3,\qquad A-B'=q^4(q^2-1)^4.
\]
Writing \(U=(A+B')/2\), \(t=(A-B')/(A+B')\in(0,1)\), and reversing
one column if \(\eta=-1\), we obtain \(U(1+\eta tP)\).

\paragraph{Equal strength for every parity.}
Represent each bit \(b\) by a pair of spins of product \((-1)^b\).
Use the same pair at every occurrence of that bit. For a nonzero mask
\(a\) on \(u_i\), pad the mask with zeros to \(m=14\) positions. Make a
ring of \(m\) four-terminal factors. Give each factor two incoming and two
outgoing terminals. At link \(j\) from factor \(j\) to factor \(j+1\)
cyclically, fill the outgoing and corresponding incoming slots as follows.
\begin{itemize}
\item The first two facing slots share a new summed spin.
\item If \(a_j=0\), the second two share another new summed spin.
If \(a_j=1\), put the two spins for bit \(j\) in these slots, one on each side.
\end{itemize}
All terminals of each factor are distinct. Use sign \(\eta\) at one
factor and positive signs at the others. Expand the product of the \(m\)
factors. Summing the first shared spin at each link forces its two
neighbors either both to use the nonconstant term or both to use the
constant term. Thus only the full and empty choices survive. The
\(2m-|a|\) shared spins occur to even powers. The resulting weight is
\[
 D_a(1+\eta v\chi_a),\qquad
 D_a=2^{2m-|a|}U^m,\quad v=t^m,\quad \chi_a=(-1)^{a\cdot u_i}.
\]
In particular \(v\) does not depend on the number of bits in the parity.

\paragraph{Encoding the graph by signs.}
Use \(K+c_{i,a}\) positive rings and \(K-c_{i,a}\) negative rings for
each \(a\ne0\), sharing only the bit spins. Their product is
\[
 D_a^{2K}(1-v^2)^K\lambda^{c_{i,a}\chi_a},\qquad
 \lambda=\frac{1+v}{1-v}>1.
\]
By the same Walsh inversion as in \eqref{eq:cost}, all rings together give
\[
 H w^{\sum_i F_i},\qquad
 w=\lambda^K,\qquad
 H=\lambda^{-\sum_i c_{i,0}}
    \prod_{i,a\ne0}\big[D_a^{2K}(1-v^2)^K\big].
\]
Make the pairs for \(x\) visible and sum all other spins. Every word occurs
and each of the \(7L-1\) hidden bits has two realizations for either value.
By \eqref{eq:lift},
\[
 M(z)=2^{7L-2} H\left[D^L\{2(w+1)\}^L+\{2(w-1)\}^L C(x)\right].
\]
As in \eqref{eq:affine}, substitution of \(T\) gives the decision threshold.
Pair products recover a maximizing word from any maximizer.

\paragraph{Graph and arithmetic.}
The centers and terminals are the two vertex classes. Each center is new
and has four distinct neighbors. Each layer has a constant number of
rings, and a bit occurs in at most two layers, giving bounded degree and
linear size. Visit the layers in order, each ring in cyclic order from a
chosen cut, and each factor one center at a time. A bag contains the at
most 28 bit spins of the layer, the at most two shared spins across the
cut throughout this ring, the four terminals of the current factor, and
one center. This covers every edge. Bit spins occupy consecutive layers,
other uncut shared spins span adjacent factors, and the cut spins span
their ring. Hence the width is at most \(28+2+4+1-1=34\).
All rational constants have fixed bit length before taking products over
layers. A sum over spins on this decomposition keeps a table of assignments
to each bag, multiplying each edge factor once and summing each spin as it
leaves. Fixing the visible spins gives the specified score. Leaving them
free gives the partition function. Clearing denominators edge by edge
leaves integers of \(O(L)\) bits since each term has that bit bound and
there are \(2^{O(L)}\) terms. This proves Theorem~\ref{thm:ising}.

\subsection*{When only the leaves are visible}

\begin{corollary}\label{cor:leaf}
For each fixed rational \(q=a/b>1\) in lowest terms, the hardness and
scoring conclusions of Theorem~\ref{thm:ising} hold with the visible set
equal to the leaves. The unsigned graph may now depend on \(q\), and the
pathwidth bound becomes \(34+2\lceil\log_2(a^2+b^2)\rceil\).
\end{corollary}

Make each old visible pair hidden and attach one new visible leaf to each
of its two spins by a positive edge. Denote the bit encoded by these two
leaves by \(z_i\). For fixed leaf spins and fixed bit \(x_i\) of the
inner pair, the two possible orientations of the inner pair contribute
the following total edge weight:
\[
 \begin{cases}
  A_0/b^2 & x_i=z_i,\\
  B_0/b^2 & x_i\ne z_i,
 \end{cases}
 \qquad A_0=a^2+b^2,\quad B_0=2ab .
\]
Indeed the two edges either agree in satisfaction or exactly one is
satisfied. Since \(A_0>B_0\), a signed difference can cancel the
contribution of a wrong leaf colour.

Add \(\ell=\lceil\log_2 A_0\rceil\) summed selector bits per layer,
represented by spin pairs. Use the ring construction with \(m=14+\ell\),
\(K=2^m\) and \(k_i\) the enlarged list length. For a mask \(s\) use
\[
 c_{i,s}=2^{m-k_i}\sum_{u\in\mathbb F_2^{k_i}}F_i(u)(-1)^{s\cdot u}.
\]
Thus the coefficients remain integral, and their Walsh sum is \(K F_i\).
Recompute \(H,w\) for the following tables with this normalization.
An absent vertex or missing required edge always uses the test
\({\bf1}\{d_i=0\}\). For a valid vertex of colour \(c_i\) with the required
edge present, interpret the selector as an integer \(j\) starting at zero.
Use the equality test on \(r_{i-1},r_i\) when \(x_i=c_i\) and \(j<A_0\).
Use the inequality test when \(x_i\ne c_i\) and \(j<B_0\). Use
\({\bf1}\{d_i=0\}\) in all remaining cases.

The inequality test swaps the columns of \(M_1\), preserving the constant
eigenvalue and reversing the difference eigenvalue. After summing the
private bit, the selector values and the inner pair, the constant eigenvalue is
\[
 f=2(w+1)2^\ell(A_0+B_0)/b^2 .
\]
The difference eigenvalue is \(g=2(w-1)(A_0^2-B_0^2)/b^2>0\) on a valid
step of the required leaf colour. It vanishes for an invalid step and for
a colour mismatch, the latter by \(B_0 A_0-A_0 B_0=0\).
The orientations of the inner pairs have already been counted. The
\(7L-1+\ell L\) other hidden bits each contribute a factor two from their
orientations. Thus the weight for any fixed leaf assignment is
\[
 2^{(7+\ell)L-2} H\left[D^L f^L+g^L C(z)\right].
\]
The threshold and search reductions follow as before. All old bit spins
occur in four-terminal factors because every nonzero mask is allocated.
Every old vertex has degree at least four. Attach the leaves on the side
opposite their neighbors and insert one extra bag per leaf edge with the
layer's bit spins and that leaf. Insert these between rings, so no ring is
interrupted. The bound \(2m+6\) on width follows, and equals 40 for \(q=2\).
All constants are fixed for each \(q\).

\section{Relative approximation at bounded width}

The exact problem has a useful contrast. The bounded-width marginal
maximization scheme of de Campos \cite[Theorem 9]{dc} and the general
factor formulation of Mau\'a \cite{maua} give the following consequence.
We include the reduction and rounding argument to specify how check
degree, zeros and redundant rows enter.

\begin{corollary}\label{cor:fptas}
Given a tree decomposition of fixed width of the combined CSS incidence
graph, a supported syndrome and independent rational error rates
\(0\le p_i\le1\), one can return an error in a class of score at least
\(\mathrm{OPT}/(1+\varepsilon)\) in time polynomial in the input size
and \(1/\varepsilon\), for rational \(0<\varepsilon\le1\).
Here \(\mathrm{OPT}\) is the best score in the syndrome fibre.
\end{corollary}

\paragraph{Local factors.}
Let \(f_i(1)=p_i,\ f_i(0)=1-p_i\). Use a choice bit \(e_i\) for each
qubit and a summed bit \(h_a\) for each X row. Maximize over \(e\) the sum
\[
 {\bf1}\{H_Ze=s\}
 \sum_h\prod_i f_i\big(e_i+(H_X^{\mathsf T}h)_i\big).
\]
For feasible \(e\) this is its class score times
\(2^{\#\mathrm{rows}(H_X)-\operatorname{rank} H_X}\).
Every class has the same multiplicity.

Root the decomposition and replace nodes with many children by binary
trees of identical bags. Assign each incidence edge once to a bag
containing its endpoints. At each bag introduce a partial parity bit for
every qubit and Z row in the bag. For a qubit it adds the \(h_a\)'s on its
assigned X edges and the child parities for that qubit. For a Z row it
adds the \(e_i\)'s on its assigned edges and the analogous child parities.
Impose these recurrences by zero-one factors, using zero for an empty sum.
At the highest occurrence of each vertex the parity is complete by
connectedness. Impose the Z syndrome there and apply the qubit likelihoods
there. Each assignment of \(e,h\) extends uniquely to the recurrence bits.

Replace each bag by the choice and X bits corresponding to its vertices,
its own partial parities and those child parities used there. This is a
bounded-size bag even for unbounded degrees. It contains every factor
assigned there. Each new bit occurs in its own bag and at most its parent,
and the original choice and X bits keep their connected subtrees.

\paragraph{Rounding messages.}
Use \(J\) bags and let \(m'\) count all binary variables after expansion.
For a subtree and fixed choices on its separator with its parent, keep
candidate tables indexed by the summed separator bits. Each table represents
one assignment of all interior choice bits. Its entries sum the product
of the subtree factors over the interior summed bits. Use an empty root
separator. To form candidates, choose the bag's choice bits and one
compatible table per child, multiply the child entries and local factors,
then sum over the summed bag variables outside the parent separator.
The same child tables must be used for
every entry of the new table. Retain pointers to the choices.

Let \(D_0\) be the product of all rate denominators. Positive entries are
in \([1/D_0,2^{m'}]\), since each likelihood occurs at most once and every
factor is at most one. Use a separate bin for zero and positive bins
\([g^j/D_0,g^{j+1}/D_0)\), \(j\ge0\), where
\(g=1+\varepsilon/(2J)\). For each fixed separator choice keep one exact
table per vector of bin indices. Any two tables in a bin agree on zeros
and are within a factor \(g\) coordinatewise. Thus every unpruned table
on a subtree of size \(j'\) has a retained counterpart with bounded loss.
The retained entries are at least the corresponding
original entries divided by \(g^{j'}\). Indeed, combine the inductive
witnesses for the children. Multiplication adds their loss exponents,
nonnegative summation preserves the bound, and pruning adds one.
At the root \(g^J\le\exp(\varepsilon/2)\le1+\varepsilon\).
The best retained score is positive, so the returned choice is feasible.

There are \(O(1+J(m'+\log D_0)/\varepsilon)\) bins per coordinate and
only constantly many coordinates. Exact table entries have denominators
dividing \(D_0\). Bin endpoints can be built by rational multiplication
with polynomial bit lengths. With at most two children, all combinations
and backtracking are polynomial for fixed width. This proves the
corollary. It approximates success probability, without a relative
guarantee for failure probability.

\section*{AI assistance}
AI tools contributed to the proof development, literature search, checks
and writing of this paper. The checks were informal.

\end{document}